\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}
\fi
\usepackage[margin=1.14in,top=1.03in,bottom=1.05in]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{xcolor}
\usepackage{tikz}
\definecolor{ink}{HTML}{164564}
\usepackage[colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={A sharp lower bound on piercing d-intervals},
 pdfauthor={Shira Zerbib},pdfkeywords={transversal number, homogeneous d-intervals, Hadwiger--Debrunner problem}}
\newcommand{\F}{\mathcal F}

\newcommand{\HD}{\mathrm{HD}_{d}}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\title{An order-sharp lower bound on piercing \texorpdfstring{$d$}{d}-intervals}
\author{Shira Zerbib\footnote{Department of Mathematics, Iowa State University,
Ames, IA 50011, USA. \href{mailto:zerbib@iastate.edu}{\texttt{zerbib@iastate.edu}}.
Shira Zerbib was supported in part by NSF CAREER award
\mbox{DMS-2336239}, Simons Foundation award \mbox{MP-TSM-00002629}, and the
Scott Hanna Professorship at Iowa State University.}}
\date{}
\begin{document}
\makeatletter
\begingroup
\renewcommand{\thefootnote}{\fnsymbol{footnote}}
\begin{center}
{\LARGE\bfseries \@title\par}
\vspace{9pt}
{\large \@author\par}
\end{center}
\endgroup
\setcounter{footnote}{0}
\makeatother

\begin{abstract}
Tardos and Kaiser proved that a family of $d$-intervals with no $p+1$ pairwise
disjoint members can be pierced by $(d^2-d+1)p$ points.
Matou\v{s}ek constructed such families requiring
$\Omega(pd^2/\log d)$ points. We improve this lower bound to
$\frac{d^2+d}{2}p$, showing
that the Tardos and Kaiser bound is sharp up to a factor of $2$.
We also show that the maximum piercing number of a family of
$d$-intervals with the $(p,q)$ property is
$\Theta(p-q+(p/q)d^{q/(q-1)})$.
This sharpens a bound of Keller and Smorodinsky and answers a
question of Matou\v{s}ek for $p=q=3$.
\end{abstract}

\section{Introduction}

A {\em $d$-interval} is a nonempty union of at most $d$ compact intervals
on the real line. The {\em piercing number} $\tau(\F)$ of a finite family
$\F$ of $d$-intervals is the minimum number of points meeting all its
members. The {\em matching number} $\nu(\F)$ is the maximum number
of pairwise disjoint members of $\F$. For $|\F|\ge p\ge q\ge2$, we say
that $\F$ has the {\em $(p,q)$ property} if among every $p$ members
some $q$ have a common point. Let $\HD(p,q)$ denote the maximum of
$\tau(\F)$ over such families. We allow repeated members, counted
with their labels.

How many points are needed to pierce a pairwise intersecting family
of $d$-intervals? For $d=1$ a single point suffices. For $d=2$ the
answer is $3$, by the construction of Gy\'arf\'as and Lehel~\cite{GL}
and the upper bound of Kaiser~\cite{Kaiser}. Building on the work of
Tardos~\cite{Tardos}, Kaiser~\cite{Kaiser} used topological methods to prove that for every $d\ge1$,
\begin{equation}\label{eq:kaiser}
 \tau(\F)\le (d^2-d+1)\nu(\F).
\end{equation}
Alon~\cite{Alon} gave a short combinatorial proof of the bound
$2d^2\nu(\F)$ and asked whether the quadratic dependence on $d$ is
necessary. Matou\v{s}ek~\cite{Matousek} constructed pairwise intersecting
families requiring $\Omega(d^2/\log d)$ points. We remove the
logarithmic factor.

\begin{theorem}\label{thm:pair}
There exists a finite family $\F$ of $d$-intervals with $\nu(\F)=1$ and   
 $\tau(\F)\ge \frac{d^2+d}{2}.$
Thus for every $d\ge1$ and $p\ge2$,
\[
 \frac{d^2+d}{2}(p-1) \le \HD(p,2)\le (d^2-d+1)(p-1).
\]
\end{theorem}

The $d$-intervals considered here are called {\em homogeneous}
in~\cite{Kaiser,Matousek}. In the separated version, the $d$ component
intervals lie on $d$ prescribed disjoint lines, one on each line.
Our lower bounds concern only the homogeneous case. For separated $d$-intervals, Matou\v{s}ek~\cite{Matousek} obtained
a lower bound of order $d^2/(\log d)^2$ for pairwise intersecting
families. We do not know if  the logarithmic factor can be removed in this setting, 
as our construction  use the freedom to split an interval
into several intervals on the same line.

For $q\ge2$, Zerbib~\cite{Zerbib} proved that
$\HD(p,q)=O_{p,q}(d^{q/(q-1)})$. Keller and
Smorodinsky~\cite{KS} improved this to $O(pd^{q/(q-1)})$ and
proved the lower bound $p-q+d$. To see why a term of order $p-q$
must appear, take $p-q$ distinct singletons and $q$ copies of a
further singleton. We determine the dependence on all $3$ parameters.

\begin{theorem}\label{thm:general}
Let $d\ge1$, $p\ge q\ge2$ and $V=(p/q)d^{q/(q-1)}$. Then
\[
 \max\left\{p-q+d,\frac{V}{64}\right\}
 \le \HD(p,q)\le p-q+1+64V.
\]
\end{theorem}

Matou\v{s}ek~\cite{Matousek} asked how many points suffice when
every $3$ members have a common point and suggested $d^{3/2}$ as a
possible order of magnitude. Zerbib~\cite{Zerbib} proved the upper
bound $O(d^{3/2})$. For $p=q=3$, Theorem~\ref{thm:general} gives
the matching lower bound, answering Matou\v{s}ek's question.

\begin{corollary}\label{cor:three}
The maximum piercing number of a family of at least $3$ $d$-intervals
in which every $3$ have a common point is $\Theta(d^{3/2})$.
\end{corollary}

\section{Proof of Theorem~\ref{thm:pair}}

We modify a construction of Dumitrescu~\cite{Dumitrescu} by removing
short open intervals, an idea of Keller and Smorodinsky~\cite{KS}.

Let $K=\frac{d^2+d}{2}$. Choose pairwise disjoint closed intervals
$B_1,\ldots,B_d$ with integer endpoints, each containing $K(2d-1)$
integers. For each $i\in[d]$, fix a family $\mathcal I_i$ of $K$
pairwise disjoint closed subintervals of $B_i$ with integer endpoints,
each containing $2d-1$ integers.

For each $i\in[d]$, let $\F_i$ consist of all sets of the form
\[
 \left(B_i\setminus\bigcup_{m\in S_i}(m-1,m+1)\right)
 \cup\bigcup_{j<i} I_j,
\]
where $S_i$ ranges over all subsets of size $d-i$ of $B_i\cap\mathbb Z$
and, for each $j<i$, $I_j$ ranges over $\mathcal I_j$.
Let $\F=\bigcup_{i=1}^d\F_i$. See Figure~\ref{fig:pair} for $d=3$.

Since removing an open interval \((m-1,m+1)\) from a union of pairwise disjoint intervals can split at most one interval into two, the set 
$
B_i\setminus\bigcup_{m\in S_i}(m-1,m+1)
$
is a union of at most \(d-i+1\) closed intervals with integer endpoints. Together with the \(i-1\) intervals \(I_j\), we have  that every member of \(\mathcal F_i\) is a union of at most \((d-i+1)+(i-1)=d\) closed intervals with integer endpoints. Thus \(\mathcal F\) is a family of \(d\)-intervals.

\begin{figure}[!htbp]
\centering
\begingroup%
\definecolor{diBase}{HTML}{1C426B}%
\definecolor{diPick}{HTML}{007064}%
\definecolor{diGone}{HTML}{B7401A}%
\definecolor{diGrid}{HTML}{AAB5BD}%
\definecolor{diInk}{HTML}{142839}%
\begin{tikzpicture}[x=3.60pt,y=.93pt,inner sep=0pt,outer sep=0pt,
  every node/.style={font=\small,text=diInk},
  kept/.style={draw=diBase,line width=2.2pt,line cap=butt},
  chosen/.style={draw=diPick,line width=3.4pt,line cap=butt}]
  \foreach \a/\b/\i in {1/30/1,36/65/2,71/100/3}{
    \node[font=\normalsize] at ({(\a+\b)/2},197) {$B_{\i}=[\a,\b]$};
    \draw[diInk,line width=.52pt] (\a,186) -- (\b,186);
    \foreach \v in {\a,\b}{\draw[diInk,line width=.65pt] (\v,184) -- (\v,188);}
    \node[anchor=east] at ({\a-1.6},178) {$\mathcal I_{\i}$};
    \foreach \k in {0,5,...,25}{
      \draw[diGrid,line width=2.8pt,line cap=butt] ({\a+\k},178) -- ++(4,0);
    }
  }
  \foreach \y in {116,56}{\draw[diGrid!65,line width=.36pt] (-18,\y) -- (101,\y);}
  \foreach \i/\y in {1/144,2/84,3/24}{
    \node[font=\normalsize,anchor=east] at (-13,\y) {$\mathcal F_{\i}$};
    \draw[diInk,line width=.64pt]
       (-9.6,{\y+21}) .. controls (-11,{\y+21}) and (-11,{\y+18}) .. (-11,{\y+14})
       -- (-11,{\y+6}) .. controls (-11,\y) and (-11,\y) .. (-12,\y)
       .. controls (-11,\y) and (-11,\y) .. (-11,{\y-6})
       -- (-11,{\y-14}) .. controls (-11,{\y-18}) and (-11,{\y-21}) .. (-9.6,{\y-21});
    \node[anchor=west,font=\normalsize] at (-8,{\y+9}) {$F_{\i}$};
    \node[anchor=west,font=\normalsize] at (-8,{\y-15}) {$F_{\i}'$};
  }
  \foreach \a/\b/\y in {
       1/7/153,9/22/153,24/30/153,
       1/12/129,14/27/129,29/30/129,
       36/47/93,49/65/93,
       36/57/69,59/65/69,
       71/100/33,71/100/9}{
    \draw[kept] (\a,\y) -- (\b,\y);
    \foreach \v in {\a,\b}{\fill[diBase] (\v,\y) circle[radius=1.6pt];}
  }
  \foreach \m/\y in {8/153,23/153,13/129,28/129,48/93,58/69}{
    \pgfmathtruncatemacro{\gapLeft}{\m-1}
    \pgfmathtruncatemacro{\gapRight}{\m+1}
    \node[text=diGone] at (\m,{\y+9.5}) {$(\gapLeft,\gapRight)$};
  }
  \foreach \a/\b/\y/\j in {
       6/10/93/1,16/20/69/1,
       21/25/33/1,46/50/33/2,
       11/15/9/1,56/60/9/2}{
    \draw[chosen] (\a,\y) -- (\b,\y);
    \node[text=diPick] at ({(\a+\b)/2},{\y+9}) {$I_{\j}=[\a,\b]$};
  }
  \foreach \y in {33,9}{\node[text=diBase] at (85.5,{\y+9}) {$S_3=\varnothing$};}

\end{tikzpicture}
\endgroup
\caption{Each row shows one member of the indicated family $\F_i$, for $d=3$ and $K=6$.
}
\label{fig:pair}
\end{figure}

We claim that \(\nu(\mathcal F)=1\). Since \(m\) is the only integer in \((m-1,m+1)\), each member of \(\mathcal F_i\) misses exactly \(d-i\) integers of \(B_i\). Any two members of \(\mathcal F_i\) meet in \(B_i\), since together they miss at most \(2(d-i)<2d-1\) of its integers. Thus \(\nu(\mathcal F_i)=1\) for every \(i\in[d]\).
Now let \(F\in\mathcal F_i\) and \(F'\in\mathcal F_j\) with \(i<j\). By construction, \(F'\) contains an interval \(I_i\in\mathcal I_i\). Since \(I_i\) contains \(2d-1\) integers and \(F\) misses only \(d-i\) integers of \(B_i\), we have \(F\cap I_i\neq\emptyset\), and hence \(F\cap F'\neq\emptyset\). Thus \(\mathcal F\) is pairwise intersecting.

We now show that $\tau(\F)\ge K$. Suppose that a set $T$ of fewer than $K$ points pierces $\F$. Since every  element in $\F$ 
 contains the integer $\floor{x}$ whenever it contains $x$, by replacing each $x\in T$ by
$\floor{x}$ we may assume that $T\subseteq\mathbb Z$. Since
\[
 \sum_{i=1}^d(d-i+1)=K,
\]
some $B_i$ contains at most $d-i$ points of $T$. Extend $T\cap B_i$
to a set $S_i$ of $d-i$ integers in $B_i$. Since $|T|<K$ and the $K$ intervals
in each $\mathcal I_j$ are pairwise disjoint, for each $j<i$ we can
choose $I_j\in\mathcal I_j$ disjoint from $T$.
Thus the corresponding member $F= \left(B_i\setminus\bigcup_{m\in S_i}(m-1,m+1)\right)
 \cup\bigcup_{j<i} I_j$ of $\F_i$
is disjoint from $T$, a contradiction.
\qed

\section{Proof of Theorem~\ref{thm:general}}

For the lower bound we construct sets $X_1,\ldots,X_M$, each a
union of $k$ intervals, so that any $q$ of the sets contain a common
interval and no point belongs to more than $q$ of them. We then
remove short open intervals from the $X_i$ so that any $q$ members
of the resulting family still have a common point, while every
piercing set must contain at least $d-k+1$ points in each $X_i$.

\begin{proposition}\label{prop:construction}
Let $p\ge q\ge2$ and $M\ge q$. If $k=\binom{M-1}{q-1}\le d$, then
\[
 \HD(p,q)\ge
 \floor{\frac{p-1}{q-1}}\ceil{\frac{M(d-k+1)}q}.
\]
Moreover, $\HD(p,q)\ge p-q+d$.
\end{proposition}
\begin{proof}
Let $[M]=\{1,\ldots,M\}$. Choose pairwise disjoint closed intervals
$B_E$, $E\in\binom{[M]}q$, with integer endpoints, each containing
$q(d-k)+1$ integers. For each $i\in[M]$, let
\[
 X_i=\bigcup_{E\ni i}B_E
 \qquad\text{and}\qquad
 \F_i=\left\{X_i\setminus\bigcup_{m\in S_i}(m-1,m+1):
 S_i\subseteq X_i\cap\mathbb Z,\ |S_i|\le d-k\right\}.
\]
Let $\F=\bigcup_{i=1}^M\F_i$.

There are $k=\binom{M-1}{q-1}$ sets $E\in\binom{[M]}q$ containing
$i$, so $X_i$ is a union of $k$ pairwise disjoint intervals.
Removing an open interval $(m-1,m+1)$ can split at most one of the
remaining intervals into two. Thus every member of $\F_i$ is a union
of at most $k+(d-k)=d$ closed intervals with integer endpoints.
Since $m$ is the only integer in $(m-1,m+1)$ and each $B_E$
contains more than $d-k$ integers, every member is nonempty. Thus $\F$ is
a family of $d$-intervals.

We claim that any $q$ members of $\F$ have a common point.
Let $F_j\in\F_{i_j}$ for $j\in[q]$. Since $M\ge q$, we can choose
$E\in\binom{[M]}q$ containing $i_1,\ldots,i_q$, even if some of
these indices coincide. Then $B_E\subseteq X_{i_j}$ for every
$j\in[q]$. Each $F_j$ misses at most $d-k$
integers of $B_E$, so together they miss at most $q(d-k)$ of its
$q(d-k)+1$ integers. Thus $F_1,\ldots,F_q$ have a common point.

We now show that $\tau(\F)\ge\ceil{M(d-k+1)/q}$.
Let $T$ be a piercing set for $\F$. Since all endpoints are integers,
each member of $\F$ containing $x$ also contains $\floor{x}$.
Thus, replacing each $x\in T$ by $\floor{x}$, we may assume that
$T\subseteq\mathbb Z$. We claim that $|T\cap X_i|\ge d-k+1$ for
every $i\in[M]$. Indeed, if $|T\cap X_i|\le d-k$, then taking
$S_i=T\cap X_i$ gives a member of $\F_i$ disjoint from $T$.

Since the intervals $B_E$ are pairwise disjoint, each point of
their union lies in a unique $B_E$ and hence belongs to $X_i$
precisely when $i\in E$. Each point of $T$ therefore
belongs to at most $q$ of the sets $X_i$, so
\[
 q|T|\ge\sum_{i=1}^M|T\cap X_i|\ge M(d-k+1).
\]

Let $g=\floor{(p-1)/(q-1)}$ and take $g$ copies of $\F$ in pairwise
disjoint intervals. If necessary, repeat members to obtain at least
$p$ members. Since $g(q-1)<p$, among any $p$ members at least $q$
belong to the same copy. These have a common point, as the argument
above also applies to repeated members. Each copy requires at least
$\ceil{M(d-k+1)/q}$ piercing points, and no point can pierce members
of two different copies. This proves the first assertion.

For $M=q$ we have $k=1$ and $X_i=B_{[q]}$ for every $i\in[q]$.
Thus $\tau(\F)\ge d$. Take one copy of $\F$, repeating members if
necessary to obtain at least $q$ members, and add $p-q$ distinct
singletons outside $B_{[q]}$. Among any $p$ members at least $q$
belong to $\F$ and hence have a common point. Each singleton
requires a separate piercing point, giving the lower bound
$\HD(p,q)\ge p-q+d$ of Keller and Smorodinsky~\cite{KS}.
\end{proof}

We will use the elementary estimate
\begin{equation}\label{eq:factorial}
 s^s\le (s+1)\cdots(2s)=\binom{2s}{s}s!\le 4^s s!
 \qquad (s\ge1).
\end{equation}

\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:general}]
Let $s=q-1$ and choose $M$ minimal with
$\binom Ms>\ceil{d/2}$. Since $\binom ss=1$, we have $M\ge q$.
By the minimality of $M$, $k=\binom{M-1}s\le\ceil{d/2}$, and hence
$d-k+1\ge d/2$. By~\eqref{eq:factorial},
\[
 \frac d2<\binom Ms\le\frac{M^s}{s!}
 \le\left(\frac{4M}{s}\right)^s.
\]
Since $s\ge q/2$ and $2^{1/s}\le2$, it follows that
\[
 \frac Mq>\frac{s}{4q}\left(\frac d2\right)^{1/s}
 \ge\frac{d^{1/s}}{16}.
\]
Let $g=\floor{(p-1)/(q-1)}$. Since $\floor{x}\ge x/2$ for $x\ge1$,
we have $g\ge (p-1)/(2(q-1))\ge p/(2q)$. Thus
Proposition~\ref{prop:construction} gives
\[
 \HD(p,q)\ge g\frac Mq(d-k+1)
 \ge\frac p{2q}\,\frac{d^{1/s}}{16}\,\frac d2
 =\frac V{64}.\qedhere
\]
\end{proof}

For the upper bound we assign a weight $w_F\in[0,1]$ to each
member $F$ of $\F$. This allows us to select each $F$ independently
with probability $w_F$. The constraint $w_F\le1$ gives rise to a
variable $z_F$ in the dual linear program. This allows us to leave
some members unpierced. We then use the $(p,q)$ property again to
pierce these members.

\begin{lemma}\label{lem:packing}
Let $\F$ be a family of $d$-intervals with the $(p,q)$ property.
Choose a representation of each member by at most $d$ closed intervals,
and let $X$ be the set of their left endpoints. Suppose $a>0$ and
\[
 qd a^{q-1}\le (q-1)!.
\]
If $0\le w_F\le1$ for every $F\in\F$ and
$\sum_{F\ni x}w_F\le a$ for every $x\in X$, then
$\sum_{F\in\F}w_F\le 2p$.
\end{lemma}
\begin{proof}
Let $W=\sum_{F\in\F}w_F$. Select each labeled member $F\in\F$
independently with probability $w_F$, and let $\mathcal A$ be the
family of selected members. Let $N$ be the number of $q$-element
subfamilies of $\mathcal A$ whose members have a common point.

Choose one member from each of these $N$ subfamilies and remove
all the chosen members from $\mathcal A$. We remove at most $N$
members. If at least $p$ remained, some $q$ of them would have a
common point, contradicting our choice of the removed members.
Thus $|\mathcal A|-N\le p-1$. Taking expectations and using
$\mathbb E|\mathcal A|=W$, we obtain
\[
 W-p+1\le\mathbb E N.
\]

To bound $\mathbb E N$ from above, we use a weighted version of
the counting argument in~\cite{Zerbib,KS}. For each subfamily
counted by $N$, choose a common point and, in each of its $q$
members, an interval containing it. The largest of the $q$ left endpoints
belongs to all the chosen intervals.

Fix $F\in\F$ and a left endpoint $x$ of one of its intervals.
By independence, the expected number of $q$-element subfamilies
of $\mathcal A$ containing $F$ in which every member contains $x$
is at most
\[
 \frac{w_F}{(q-1)!}
 \left(\sum_{\substack{G\in\F\setminus\{F\}\\ x\in G}}w_G\right)^{q-1}
 \le\frac{w_F a^{q-1}}{(q-1)!}.
\]
Indeed, for each choice of $q-1$ distinct members $G\ne F$ containing
$x$, the product of their weights occurs $(q-1)!$ times in the
expansion, once for each ordering of these members. Summing over
$F$ and its at most $d$ left endpoints counts each subfamily
contributing to $N$ at least once.
Thus
\[
 W-p+1\le\mathbb E N\le\frac{Wd a^{q-1}}{(q-1)!}\le\frac Wq.
\]
It follows that $W\le q(p-1)/(q-1)\le2p$.
\end{proof}

\begin{lemma}\label{lem:rounding}
Let $\F$ and $X$ be as in Lemma~\ref{lem:packing}. Suppose that
$y_x,z_F\ge0$ satisfy
\[
 \sum_{x\in X\cap F}y_x+z_F\ge1\qquad(F\in\F).
\]
Let $Y=\sum_{x\in X}y_x$ and $Z=\sum_{F\in\F}z_F$. Then
\[
 \tau(\F)\le p-q+1+2dY+2Z/q.
\]
\end{lemma}
\begin{proof}
For an interval $I$, let its weight be $\sum_{x\in X\cap I}y_x$.
We first show that all intervals of weight at least $1/(2d)$ can
be pierced by at most $2dY$ points. Traverse $X$ from left to right,
adding the weights of the points as we go. Whenever the sum reaches
or exceeds $1/(2d)$, select the current point and reset the sum to
$0$. Each selection accounts for weight at least $1/(2d)$, so we
select at most $2dY$ points. If an interval contains no selected point, its
weight is accumulated without a reset and is therefore less than
$1/(2d)$.

If $z_F\le1/2$, then $\sum_{x\in X\cap F}y_x\ge1/2$, and $F$
is a union of at most $d$ intervals. Thus some interval of $F$
has weight at least $1/(2d)$ and is pierced. Every member $F$
still unpierced therefore satisfies $z_F>1/2$,
and there are at most $2Z$ such members.

As long as at least $p$ members remain unpierced, choose a point
common to $q$ of them. This takes at most $2Z/q$ points. If more
than $p-q$ members remain unpierced, add previously pierced members
to obtain a subfamily of size $p$. By the $(p,q)$ property, some
point pierces at least $q$ of these $p$ members. This point misses
at most $p-q$ members of the subfamily, which contains all the
members still unpierced. Piercing each remaining member individually
gives
\[
 \tau(\F)\le 2dY+2Z/q+1+p-q.\qedhere
\]
\end{proof}

\begin{proof}[Proof of the upper bound in Theorem~\ref{thm:general}]
Let $s=q-1$, $u=d^{1/s}$ and $a=q/(16u)$. Since $q\le2^s$ and
$q\le2s$, by~\eqref{eq:factorial} we have
\[
 qd a^s=q(q/16)^s\le(q/8)^s\le(s/4)^s\le s!.
\]
Let $\F$ be a family of $d$-intervals with the $(p,q)$ property
and let $X$ be as in Lemma~\ref{lem:packing}.
By this lemma, the maximum of $\sum_{F\in\F}w_F$ subject to
$0\le w_F\le1$ for $F\in\F$ and $\sum_{F\ni x}w_F\le a$ for $x\in X$
is at most $2p$. The dual program minimizes $aY+Z$ subject to the
constraints of Lemma~\ref{lem:rounding}, where $y_x$ corresponds
to the constraint at $x$ and $z_F$ to the constraint $w_F\le1$.
By linear programming duality, there are feasible weights with
$aY+Z\le2p$. Since $a\le dq$,
\[
 2dY+\frac{2Z}q\le \frac{2d}a(aY+Z)\le \frac{4pd}a
 =64\,\frac pq\,d^{q/(q-1)}.
\]
Thus Lemma~\ref{lem:rounding} gives $\tau(\F)\le p-q+1+64V$,
as desired.
\end{proof}

\paragraph{Acknowledgment.}
The proofs of Theorems~\ref{thm:pair} and~\ref{thm:general},
Corollary~\ref{cor:three} and Proposition~\ref{prop:construction}
have been formalized in Lean 4.
The author used OpenAI's ChatGPT to help develop the proofs, prepare
the manuscript and formalize the results in Lean.

\end{document}